\documentclass[10pt,twocolumn]{article}
\usepackage[letterpaper,margin=0.72in,columnsep=0.25in]{geometry}
\usepackage{amsmath,amsthm,booktabs,array,tabularx,graphicx}
\usepackage[T1]{fontenc}
\IfFileExists{newtxtext.sty}{\usepackage{newtxtext,newtxmath}}{\usepackage{txfonts}}

\usepackage{microtype}
\usepackage{xcolor}
\usepackage[font=small,labelfont=bf]{caption}
\usepackage[numbers,sort&compress]{natbib}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{cleveref}
\graphicspath{{figures/}}
\hypersetup{pdftitle={A cubic correlation threshold for Milnor's isospectral tori},pdfauthor={Mark Gladden},pdfsubject={Cubic temporal correlations, isospectral flat tori, and conditional formal selection}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}

\DeclareMathOperator{\covol}{covol}

\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}

\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\inner}[2]{\left\langle#1,#2\right\rangle}
\newcommand{\GE}{\Gamma_E}
\newcommand{\GD}{\Gamma_D}
\newcommand{\calF}{\mathcal F}
\title{A cubic correlation threshold\\for Milnor's isospectral tori}
\author{Mark Gladden\\\small EQP AI, independent research laboratory\\\small\href{https://eqp.ai}{eqp.ai}}
\date{7 November 2026}
\begin{document}
\twocolumn[\maketitle
\begin{abstract}
Can the temporal correlations of one spatially integrated observable distinguish two isospectral manifolds? We answer this question for the pure Wick cube of a free massive scalar field on Milnor's flat tori associated with $E_8\oplus E_8$ and $D_{16}^{+}$. Their ordered Euclidean correlations agree through five insertions for every positive mass and all positive time gaps. At mass one, in a fixed lattice normalization, they differ at six insertions. The proof combines three ingredients: classical equality of lattice theta series through degree three; a momentum-conservation argument selecting only root flows at the joint cut energy $(3,6,9,6,3)\sqrt3$; and an exact computer-assisted count of all 55 contributing cubic multigraphs. Only the simple $K_{3,3}$ class contributes to the difference, which also survives in the connected correlation. This gives an exact, pair-specific threshold for full correlation functions. A separate four-dimensional example illustrates finite acquisition: three two-point values distinguish Schiemann's known isospectral pair under explicit calibration, nuisance, truncation and observation-error bounds.

\end{abstract}
\vspace{0.6em}]

\section{Introduction}\label{sec:intro}
The Laplace spectrum of a flat torus counts reciprocal lattice vectors of each length. It does not determine their additive configurations. Milnor's sixteen-dimensional isospectral, nonisometric tori~\cite{milnor} provide a concrete setting in which to ask how much of that missing information remains visible after every spatial coordinate has been integrated out.

We retain one fixed observable: the spatial integral of the normal-ordered cube of a free massive scalar field. The dynamics are Gaussian; the observable is nonlinear. Spatial integration imposes momentum conservation at each insertion, so even its two-insertion correlation sums over momentum triangles. Higher correlations join these triangles into conserved flows on cubic graphs. The data have no mode labels or adjustable spatial profiles: at insertion order $n$, they form a function of only $n-1$ positive time gaps. The central question is whether a lattice distinction survives these contractions and this restricted temporal dependence.

The information in eigenfunction products is established prior work. Rabad\'an and Shiu expressed compactification couplings through eigenfunction triple products~\cite[Sec.~7]{rabadan}. Schaefer's characterization uses the complete indexed triple-product tensor, together with the spectrum, to characterize isometry~\cite[Theorem~1]{schaefer}; related consistency relations underlie spectral bootstrap bounds~\cite[Sec.~1]{bonifacio}. Our observable retains weighted contractions of this information rather than the full mode-indexed tensor. Integrated Wick observables also occur in Dang's study of Gaussian free fields: in dimensions two to four, his Wick-square partition function is equivalent to Laplace spectral data~\cite[Corollary~2.3]{dang}. That result uses a static Green-kernel model and its own regularization, distinct from the separated-time massive kernel considered here.

For the Milnor pair, Hamilton obtained a threshold for the dimensions of source tori whose harmonic-map energy spectra distinguish the two targets~\cite[Theorem~1.5]{hamilton}. The underlying lattice theta series agree through degree three and differ at degree four. Gaberdiel and Volpato studied the associated meromorphic conformal field theories, whose vacuum amplitudes first differ at genus five~\cite{gaberdiel}. Neither threshold settles the present question: the graph family, parameter restrictions and weighting of our temporal observable are different.

Our main result supplies the required passage from a lattice invariant to the actual temporal data. The theta identities imply equality through five cubic insertions. At six insertions and mass one, an all-shell argument isolates one joint-energy atom; exact counting then shows that its difference survives the complete Wick sum. The distinguishing information is therefore accessible from a single full correlation function, with all degeneracies and graph contributions retained.

Section~\ref{sec:model} states the result and observation model. Sections~\ref{sec:theta}--\ref{sec:count} prove the lower-order identity, the selector and the coefficient calculation. Section~\ref{sec:finite} gives a shorter finite-sampling illustration for Schiemann's four-dimensional pair, already distinguished by the higher lattice invariant of Cervi\~no and Hein~\cite[Sec.~4.3]{cervinoheat}. It illustrates a separate acquisition problem; it does not implement the Milnor-pair theorem with finitely many noisy readings. Other retained reconstruction and covering-space results are preserved in the supplementary deferred-findings note.

\section{Observable and main result}\label{sec:model}
\subsection{Reciprocal lattices and separated times}
Let $\Gamma\subset\R^d$ be a full-rank Euclidean lattice, with dual $\Gamma^*=\{x:\inner{x}{p}\in\Z\text{ for all }p\in\Gamma\}$. Set
\begin{equation}\label{eq:torus}
 M_\Gamma=\R^d/(2\pi\Gamma^*),\qquad
 V_\Gamma=\frac{(2\pi)^d}{\covol(\Gamma)}.
\end{equation}
The eigenvalues of the positive Laplacian are $|p|^2$, $p\in\Gamma$, with their multiplicities. Fix $m>0$ and put $\omega_p=(m^2+|p|^2)^{1/2}$. The free vacuum kernel at positive Euclidean separation $s$ is
\begin{equation}\label{eq:kernel}
 K_s(x-y)=\frac1{V_\Gamma}\sum_{p\in\Gamma}
 \frac{e^{ip\cdot(x-y)}e^{-s\omega_p}}{2\omega_p}.
\end{equation}
We use the pure observable
\begin{equation}\label{eq:observable}
 A(t)=\int_{M_\Gamma}:\!\phi(t,x)^3\!:\,dx
\end{equation}
with vacuum normal ordering and no factor $1/3!$. For $t_1<\cdots<t_n$, let
\begin{equation}\label{eq:correlation}
\begin{split}
 G_{n,\Gamma}(\boldsymbol\tau;m)&=\langle A(t_n)\cdots A(t_1)\rangle,\\
 \tau_r&=t_{r+1}-t_r>0.
\end{split}
\end{equation}
These expressions mean limits of normal-ordered spectral cutoffs at separated times, equivalently the convergent Wick sums below. We do not assert that the unsmeared equal-time cubic is a bounded operator, or that it creates a normalizable vacuum vector in sixteen spatial dimensions. All conclusions concern the separated-time functions. The subscript $n$ counts cubic insertions; $G_6$ involves eighteen elementary field factors.

For even $n$, let $\mathcal M_n$ be the loopless cubic multigraphs on the labelled vertices $1,\ldots,n$. Parallel edges and disconnected graphs are allowed. Write $m_{ij}$ for the edge multiplicity and $|E(H)|=3n/2$ for the number of edges. Give the individual edge factors distinct labels and orient them from the earlier to the later vertex. If $\partial p=0$ denotes momentum conservation, Wick expansion gives
\begin{equation}\label{eq:wick}
\begin{split}
 G_{n,\Gamma}
 &=V_\Gamma^{-n/2}\sum_{H\in\mathcal M_n}w(H)
   \sum_{\substack{p\in\Gamma^{E(H)}\\\partial p=0}}
   \prod_{e\in E(H)}\frac{e^{-s_e\omega_{p_e}}}{2\omega_{p_e}},\\
 w(H)&=\frac{(3!)^n}{\prod_{i<j}m_{ij}!},\qquad
 s_e=t_{\mathrm{head}(e)}-t_{\mathrm{tail}(e)}.
\end{split}
\end{equation}
The factor $V_\Gamma^{-n/2}$ comes from $n$ spatial integrals and $3n/2$ propagators. For $n=2$, the unique graph has weight $6$, recovering
\begin{equation}\label{eq:g2}
 G_{2,\Gamma}(t;m)=\frac{3}{4V_\Gamma}
 \sum_{p,q\in\Gamma}
 \frac{e^{-t(\omega_p+\omega_q+\omega_{p+q})}}
 {\omega_p\omega_q\omega_{p+q}}.
\end{equation}
Odd $n$ gives zero by Gaussian parity.

\subsection{Cut energies and exact coefficient access}\label{sec:access}
Each edge crosses the ordered cuts between its endpoints. Define
\begin{equation}\label{eq:cuts}
 \sigma_r(H,p)=\sum_{e:\,\mathrm{tail}(e)\le r<\mathrm{head}(e)}
 \omega_{p_e}\quad(1\le r<n).
\end{equation}
Then $\sum_e s_e\omega_{p_e}=\sum_r\tau_r\sigma_r$. Thus \eqref{eq:wick} is the Laplace transform of a positive atomic measure on the joint cut energies. Coincident energies are summed; no spectral simplicity or global rational independence is assumed.

\begin{lemma}[Positive-time convergence and uniqueness]\label{lem:access}
For fixed $n$ and $m>0$, the sums in \eqref{eq:wick} converge absolutely at every positive gap vector. Their joint-energy measures are locally finite. Equality of the full positive-gap correlation functions implies equality of these measures, including every atom coefficient.
\end{lemma}
\begin{proof}
Choose a spanning tree in each connected component. Its chord momenta $k_1,\ldots,k_g\in\Gamma$ parametrize all conserved flows; they occur among the edge momenta themselves. If $\tau_{\min}>0$, then
\[
 \sum_e s_e\omega_{p_e}\ge
 \tau_{\min}\sum_{a=1}^g|k_a|.
\]
The reciprocal-frequency product is at most $(2m)^{-|E(H)|}$. Exponential decay dominates polynomial lattice-point growth, so the sum converges. There are finitely many graphs. If all $\sigma_r$ are bounded, every edge frequency is bounded because every edge crosses a cut. Only finitely many lattice assignments remain. Finally, tilting the measure by any fixed positive gap vector makes it finite. Uniqueness of its multivariate Laplace transform gives uniqueness of the original locally finite measure. Appendix~\ref{app:analytic} supplies the elementary uniqueness reduction.
\end{proof}
This is access from an exact function. It supplies no stable finite-sample extraction of an atom and no prescribed gap tuple at which a particular atom dominates the full signal.

\subsection{The threshold theorem}\label{sec:main}
Define
\begin{equation}\label{eq:milnor}
 \GE=E_8\oplus E_8,\qquad \GD=D_{16}^{+}.
\end{equation}
Both are even unimodular lattices, so the tori in \eqref{eq:torus} have the common volume $V=(2\pi)^{16}$. They are isospectral and nonisometric~\cite{milnor,hamilton}. Our scaling places their nonzero shortest reciprocal vectors at squared norm two. Masses use this momentum unit and time gaps its inverse.

\begin{theorem}[First distinguishing insertion order]\label{thm:main}
For the pure observable \eqref{eq:observable} on the two tori \eqref{eq:milnor},
\begin{equation}\label{eq:lowequal}
 G_{n,\GE}(\boldsymbol\tau;m)=G_{n,\GD}(\boldsymbol\tau;m)
 \quad(1\le n\le5)
\end{equation}
for every $m>0$ and every positive gap vector. At $m=1$, set
\begin{equation}\label{eq:target}
 \boldsymbol\sigma_*=(3,6,9,6,3)\sqrt3.
\end{equation}
If $C_\Gamma$ is the atom coefficient of $e^{-\boldsymbol\tau\cdot\boldsymbol\sigma_*}$ in $G_{6,\Gamma}$, then
\begin{equation}\label{eq:coefficientdifference}
 C_{\GE}-C_{\GD}=\frac{940\,584\,960}{V^3\,3^{9/2}}>0.
\end{equation}
The connected six-insertion correlation has the same coefficient difference. Consequently, at mass one the first distinguishing insertion order for this pair and this channel is exactly six.
\end{theorem}

The coefficient calculation is computer-assisted: Appendix~\ref{app:rootcount} specifies the finite root sets, completion algorithm and symmetry-orbit check. The theorem concerns exact full gap functions for this pair and observable. The highly degenerate spectra are retained; no universal reconstruction or simple-spectrum optimality claim is made.

\paragraph{Proof structure.}
For connected cubic graphs, insertion orders two, four and six correspond to cycle ranks two, three and four. Section~\ref{sec:theta} uses the first two ranks to prove the lower-order identity. Section~\ref{sec:selector} uses the five physical cut energies to exclude every non-root shell and every noncrossing graph. Section~\ref{sec:count} counts all remaining contractions and obtains the nonzero coefficient. Laplace uniqueness then converts that coefficient difference into nonidentity of the exact functions. Each step is needed: a degree-four theta difference alone does not establish temporal accessibility.

\section{Equality through five insertions}\label{sec:theta}
For a connected cubic graph with $v$ vertices and $e=3v/2$ edges, the cycle rank (the number of independent momentum loops) is
\begin{equation}\label{eq:genus}
 g=e-v+1=\frac v2+1.
\end{equation}
For a fundamental-cycle matrix $B$, the relation $p_e=\sum_{a=1}^gB_{ea}k_a$ parametrizes all conserved lattice flows over the integers. For $s>0$,
\begin{equation}\label{eq:subordination}
 \frac{e^{-s\sqrt{m^2+|p|^2}}}{2\sqrt{m^2+|p|^2}}
 =\frac1{2\sqrt\pi}\int_0^\infty
 u^{-1/2}e^{-u(m^2+|p|^2)-s^2/(4u)}\,du.
\end{equation}
Inserting this identity on every edge turns the momentum sum into
\begin{equation}\label{eq:theta}
 \sum_{k\in\Gamma^g}
 \exp\!\left[-\sum_{a,b=1}^g
 (B^{\mathsf T}\operatorname{diag}(u)B)_{ab}
 \inner{k_a}{k_b}\right].
\end{equation}
The matrix is positive definite: the $u_e$ are positive and $B$ has full column rank. Our convention is
\[\Theta_\Gamma^{(g)}(Z)=\sum_{k\in\Gamma^g}e^{\pi i\sum_{ab}Z_{ab}\inner{k_a}{k_b}}.\]
Expression \eqref{eq:theta} is this theta value at $Z=iB^{\mathsf T}\operatorname{diag}(u)B/\pi$. Nonnegativity permits Tonelli's theorem, and Lemma~\ref{lem:access} gives finiteness.

The classical identity
\begin{equation}\label{eq:classicaltheta}
 \Theta_{\GE}^{(g)}=\Theta_{\GD}^{(g)}\qquad(g=1,2,3)
\end{equation}
is due to the work of Witt, Igusa, and Kneser. Igusa proves the degree-three identity and the nonzero degree-four difference in the application of his Theorem~5~\cite[pp.~853--854]{igusa}; Hamilton states the full hierarchy and its historical attribution~\cite[p.~4]{hamilton}. At two insertions, the connected graph has $g=2$; at four, connected graphs have $g=3$. Disconnected four-vertex graphs factor into two-vertex components. Equal volumes and graph multiplicities then imply equality of the even correlations through four, while odd correlations vanish. This proves \eqref{eq:lowequal}.

The failure of \eqref{eq:classicaltheta} in degree four does not by itself prove that $G_6$ differs. The matrices in \eqref{eq:theta}, their integration weights, and the physical edge separations form a restricted observation map. Moreover, the genus-four equality on the classical Jacobian locus relevant to chiral CFT amplitudes~\cite[Sec.~4.3, Eq.~(4.47)]{gaberdiel} is a different restriction. Classical and tropical graph period constructions must be distinguished~\cite{chua}. The next sections calculate a physical coefficient directly, without relying on either inference.

\section{A mass-one selector for the physical time gaps}\label{sec:selector}
\begin{lemma}[All-shell selection]\label{lem:selector}
Let every edge momentum belong to either $\GE$ or $\GD$, using the same lattice on all edges. At $m=1$, a conserved flow on a loopless cubic multigraph with six ordered vertices has cut-energy vector \eqref{eq:target} if and only if every edge joins $\{1,2,3\}$ to $\{4,5,6\}$ and every edge momentum has squared norm two.
\end{lemma}
\begin{proof}
\emph{Frequency sector.} Evenness gives $|p|^2\in2\N_0$, so every frequency is the square root of an odd positive integer. Write it uniquely as $k\sqrt d$, with $d$ squarefree and $k$ a positive odd integer. Distinct squarefree radicals are linearly independent over $\mathbb Q$: in a multiquadratic field they transform by distinct characters of its sign-change group. Thus a positive frequency sum equal to $N\sqrt3$ contains only terms $k\sqrt3$. Every edge crosses at least one cut, so the target vector puts every edge in this sector. In particular, zero momentum, with frequency one, is excluded.

\emph{First vertex.} The first cut contains exactly three edges and has multiplier sum three. Every multiplier is positive and odd; all three therefore equal one and their squared momentum norms are two.

\emph{Next two vertices.} Suppose earlier outgoing edges are roots. At vertex two or three let $j$ be the number of incoming edges. Its incoming edges are among those earlier root edges. There are $3-j$ outgoing edges. The target cut-energy increment is $3\sqrt3$, so the outgoing odd multipliers sum to $3+j$. There are four cases:
\begin{center}
\small
\begin{tabular}{ccl}
\toprule
$j$ & Outgoing multipliers & Consequence\\
\midrule
0 & $1,1,1$ & three root edges\\
1 & $1,3$ or $3,1$ & impossible\\
2 & $5$ & impossible\\
3 & none & impossible\\
\bottomrule
\end{tabular}
\end{center}
For $j=1$, an outgoing frequency $3\sqrt3$ would require squared norm $26$. Momentum conservation expresses that vector as a difference of two roots, whose squared norm is at most $(2\sqrt2)^2=8$. For $j=2$, the single outgoing frequency $5\sqrt3$ requires squared norm $74$, but its momentum is a sum of two roots and has squared norm at most eight. For $j=3$, there is no outgoing edge to supply the required positive increment.

Hence the first three vertices each have no incoming edge and emit three roots. Cubicity gives nine edges in total, all crossing the middle cut. They fill the total degree of the last three vertices, so no other edges exist. The remaining cut energies are $6\sqrt3$ and $3\sqrt3$. Conversely, any crossing root flow has the five crossing counts $3,6,9,6,3$, proving the reverse implication.
\end{proof}

The increment used here is an accounting identity for adjacent time cuts. Momentum is conserved at an insertion; energy need not be. This distinction matters for interpreting the Euclidean graph.

\begin{figure*}[t]
\centering\includegraphics[width=0.96\textwidth]{temporal_cuts.pdf}
\caption{The selected atom and its finite count. Left: the simple $K_{3,3}$ graph drawn in chronological order. Each dashed line is an actual time cut; the nine root edges cross the five cuts $3,6,9,6,3$ times. Edge separations are sums of the five gaps, not independently tunable parameters. Right: a conserved root flow as a $3\times3$ array. Fixing the first row forces the third row from the second. Requiring every entry to be a root leaves 542 or 158 second rows. The complete reflection orbit justifies the common multiplier $26\,880$. The other 54 selected multigraphs are retained in Table~\ref{tab:graphs}. Line crossings are not vertices.}\label{fig:selector}
\end{figure*}

\subsection{Why the mass and pure observable matter}
The argument allows resonances. In both examples, the integer sublattice contains $(5,1,0,\ldots)$, of squared norm $26$ and frequency $3\sqrt3$ at mass one. It is momentum conservation at a cubic vertex that excludes it from the selected atom. A global frequency-nonresonance assumption would be false.

The mass is also material. At $m^2=2$, take
\[
 p=(3,2,1,0,\ldots),\quad
 q=(-2,-3,-1,0,\ldots),\quad r=p+q.
\]
Their squared norms are $14,14,2$, and their frequencies are $4,4,2$. A root input can split into the two non-root outputs with the required increase of three root-frequency units. This refutes an unchanged extension of the local selector to that mass; it does not prove equality of the two full sixth-insertion functions there.

Likewise an unrestricted spatially smeared linear addition $\int h(x)\phi(t,x)\,dx$ to \eqref{eq:observable} can create a norm-26 one-particle state at the first insertion. A spatially constant smearing would excite only the zero mode; the stated counterexample uses nonconstant smearing. The pure-cubic first-cut argument then does not apply. No immunity to arbitrary linear contamination is asserted for Theorem~\ref{thm:main}.

\section{The coefficient survives the full Wick sum}\label{sec:count}
\subsection{Root flows on the simple graph}
Orient the selected edges from the early to the late triple. A root flow on $K_{3,3}$ is a $3\times3$ array of roots with zero sum in every row and column. Fix its first row $(a,b,c)$ with $a+b+c=0$. Its second row is $(d,e,f)$ with $f=-d-e$; the last row is forced to be
\begin{equation}\label{eq:lastrow}
 (-a-d,\,-b-e,\,-c-f).
\end{equation}
The admissible choices are exactly those for which these three vectors and $f$ are roots.

Both systems have 480 roots, and each root has 56 partners of inner product $-1$. There are therefore $26\,880$ ordered first rows. The standard root coordinates are particularly small: an $E_8$ block contains the 112 vectors $\pm e_i\pm e_j$ and the 128 half-coordinate vectors with an even number of minus signs. For $E_8\oplus E_8$, use either block. The roots of $D_{16}^{+}$ are the 480 vectors $\pm e_i\pm e_j$; its spinor coset starts at squared norm four.

For the representative $a=e_1-e_2$, $b=e_2-e_3$, $c=e_3-e_1$, the complete finite count is
\begin{center}
\small
\begin{tabular}{lrrr}
\toprule
Root system & $d$ choices & $e$ per $d$ & Subtotal\\
\midrule
$E_8\oplus E_8$ & 2 & 1 & 2\\
 & 54 & 10 & 540\\
$D_{16}$ & 2 & 1 & 2\\
 & 52 & 2 & 104\\
 & 2 & 26 & 52\\
\bottomrule
\end{tabular}
\end{center}
The totals are 542 and 158. To pass from this representative row to all rows, the reflection computation verifies equality of its orbit with the entire set of $26\,880$ ordered root pairs of inner product $-1$. Isometries preserve completions, so every first row has the same count. This is a full finite-orbit check, not an inference from sampled rows. Appendix~\ref{app:rootcount} gives the exhaustive algorithm. Thus
\begin{equation}\label{eq:k33counts}
\begin{aligned}
 N_E(K_{3,3})&=26\,880\cdot542=14\,568\,960,\\
 N_D(K_{3,3})&=26\,880\cdot158=4\,247\,040.
\end{aligned}
\end{equation}
The explicit root lists and two exact implementations certify these finite counts. Their role is to complete the analytic proof with reproducible integer arithmetic.

\subsection{All contraction types and normalization}
The selected graphs correspond to the nonnegative integer matrices $M=(m_{ij})_{i,j=1}^3$ with every row and column sum three. There are 55 labelled matrices and five classes under row and column permutations. Table~\ref{tab:graphs} includes every class, including disconnected graphs and parallel edges.

\begin{table*}[t]
\centering
\small
\begin{tabular}{lrrr r c}
\toprule
Representative rows & Labelled matrices & $w(M)$ per matrix & $N_E(M)$ & $N_D(M)$ & Connected\\
\midrule
$003;030;300$ & 6 & 216 & $19\,421\,724\,672\,000$ & same & no\\
$003;120;210$ & 18 & $1\,944$ & $40\,461\,926\,400$ & same & no\\
$012;111;210$ & 18 & $11\,664$ & $84\,295\,680$ & same & yes\\
$012;120;201$ & 12 & $5\,832$ & $84\,295\,680$ & same & yes\\
$111;111;111$ & 1 & $46\,656$ & $14\,568\,960$ & $4\,247\,040$ & yes\\
\bottomrule
\end{tabular}
\caption{Complete root-flow accounting for the selected atom. A row such as $012$ lists its three edge multiplicities. $N_\Gamma(M)$ counts conserved assignments to distinct edge factors; $w(M)=(3!)^6/\prod m_{ij}!$ counts Wick pairings yielding that multiplicity matrix. Only the last class, $K_{3,3}$, differs between the two lattices.}\label{tab:graphs}
\end{table*}

The equalities in the first four rows have a simple reduction. A triple edge is a separate two-vertex component, with $26\,880$ ordered root triangles. At a double edge, conservation forces the two remaining external root momenta to agree up to the orientation convention. Its two internal roots have exactly 56 decompositions. Removing such a pair reduces the flow count. The four common counts are therefore
\begin{equation}\label{eq:bubblecounts}
 26\,880^3,\quad 26\,880^2\cdot56,\quad
 26\,880\cdot56^2,\quad 26\,880\cdot56^2.
\end{equation}
Appendix~\ref{app:rootcount} makes the graph enumeration reproducible. As a multiplicity check, the sum of $w(M)$ over all 55 matrices is $9!=362\,880$, the number of bijections between the nine early and nine late field slots.

Let $T_\Gamma=\sum_M w(M)N_\Gamma(M)$, where the sum is over all 55 labelled matrices. The first four classes agree, so
\begin{equation}\label{eq:totals}
\begin{aligned}
 T_E-T_D&=46\,656(14\,568\,960-4\,247\,040)\\
 &=481\,579\,499\,520.
\end{aligned}
\end{equation}
The full totals, including the common disconnected terms, are recorded in Appendix~\ref{app:rootcount}.
Every selected term has nine root propagators and six spatial integrals. Its common factor is $V^{-3}(2\sqrt3)^{-9}$. Dividing the last line of \eqref{eq:totals} by $2^9$ gives \eqref{eq:coefficientdifference}. Lemma~\ref{lem:access} then proves nonidentity of the full functions and completes the moment part of Theorem~\ref{thm:main}.

\subsection{Connected correlation}
The connected correlation is the cumulant of the six composite insertions, equivalently the sum of connected Wick graphs. The last three classes of Table~\ref{tab:graphs} are connected, and only the last differs. Hence its coefficient difference is again \eqref{eq:coefficientdifference}. Equivalently, all disconnected cumulant subtractions agree because all lower moments agree. Appendix~\ref{app:rootcount} records the individual connected coefficients.

The common disconnected contributions are large, so the isolated $K_{3,3}$ count ratio is not the relative contrast of the full atom. Nor is either atom contrast a finite-gap noise margin. Measuring a cumulant would additionally require error control for the lower-moment subtractions.

\section{Finite sampling: a separate four-dimensional example}\label{sec:finite}
Theorem~\ref{thm:main} proves nonidentity of full functions; it does not select a finite set of gaps with a controlled signal margin. A complementary result is available for Schiemann's four-dimensional pair~\cite{schiemann,nilsson}. The pair and its higher-invariant distinction are classical~\cite[Sec.~4.3]{cervinoheat}. Here the contribution is a certificate using three values of the same cubic two-point observable. Appendix~\ref{app:finite} gives the matrices, full observation model and proof.

At $m=1$, write $y(t)=(4V_4/3)G_2^{\mathrm{obs}}(t)$, where $V_4=(2\pi)^4/\sqrt{1729}$. The allowed nuisance is an additive scalar and a fixed spatially smeared linear field. The normalized signal has the form
\[
 y(t)=S_\Gamma(t)+a+b_0e^{-t}+\sum_{i>0}\beta_i e^{-\omega_i t},
\]
with nonnegative weights, where $S_\Gamma$ is the sum in \eqref{eq:g2} without its prefactor. Assume $\sum_{i>0}\beta_i e^{-3\omega_i}\le B$. The candidate metrics, mass, gain and time gaps are known exactly; the observation error is absolute in this normalization.

Use the three gaps $3,3+\log2,3+2\log2$ and the contrast
\begin{equation}\label{eq:filter}
 \calF[y]=\tfrac12y(3)-\tfrac32y(3+\log2)+y(3+2\log2).
\end{equation}
It annihilates the unrestricted scalar and zero-mode terms. Its residual linear contribution lies in $[0,B/2]$, and sample errors bounded by $\epsilon$ produce contrast error at most $3\epsilon$.

For each candidate, exact finite enumeration and an all-mode tail bound enclose the possible true contrast in an interval $I_j$. Retain precisely those $j$ for which $I_j$ intersects $[\widehat F-3\epsilon,\widehat F+3\epsilon]$. Proposition~\ref{prop:finite} proves that a candidate-interval gap greater than $6\epsilon$ guarantees the correct singleton for every allowed nuisance and observation error.

The norm-squared cutoff $80$ retains 787 vectors in each lattice. The omitted-mode contrast is below $5.206200\times10^{-14}$. With $B=\epsilon=10^{-13}$, the complete candidate-interval gap is greater than
\begin{equation}\label{eq:gapvalue}
 2.23082275568\times10^{-12}>6\times10^{-13}.
\end{equation}
Figure~\ref{fig:finite-candidate-intervals} includes the observation-error extensions. This is a known-candidate decision from three estimated correlations, not three detection events; no repetition count or detector model is supplied. With unbounded canceled nuisances, uncertain mass or timing can cause unbounded leakage, so those uncertainties are excluded. A finite noisy certificate for the Milnor pair remains open.

\begin{figure}[t]
\centering\includegraphics[width=\columnwidth]{finite_candidate_intervals.pdf}
\caption{Finite decision for the four-dimensional pair. Dark bars are the candidate intervals $I_j$, including tails and the nuisance allowance. Pale bars are the allowed observed contrasts $I_j+[-3\epsilon,3\epsilon]$ for $\epsilon=10^{-13}$. Their disjointness is the decision guarantee. The common offset is removed only for display; all endpoints are computed from the saved rational bounds.}\label{fig:finite-candidate-intervals}
\end{figure}

\section{Scope, interpretation, and remaining questions}\label{sec:discussion}
The two examples isolate different aspects of the observation. For the Milnor pair, a classical theta identity gives an exact lower-order obstruction and an explicit physical atom gives the matching sixth-insertion witness. For the four-dimensional pair, a full forward calculation and a tail bound provide an actual finite-data decision. The latter does not transfer its error budget, dimension, or truncation method to the former.

The principal unresolved problem is a certified finite positive-gap contrast, or finite filter, for the same Milnor pair at $m=1$. The coefficient in \eqref{eq:coefficientdifference} proves nonidentity, but does not bound the rest of the signal at a proposed set of gaps. A finite certificate must control all omitted flows and, if cumulants are used, all subtraction errors. Evaluating only the root-shell term would not meet that requirement.

The mass-one restriction of the selector and the pure-observable restriction also remain material. The examples in Section~\ref{sec:selector} identify failures of the existing coefficient proof under altered assumptions; they are not indistinguishability theorems for those altered models. No classification of exceptional masses or general robustness theorem is supplied.

The free field with a nonlinear observable should also be distinguished from the interacting compactifications of Rabad\'an--Shiu and the chiral CFT amplitudes of Gaberdiel--Volpato. Those works establish closely related mechanisms with different data. The present contribution is the observation-specific access and complete coefficient calculation. It does not claim the discovery of the lattices, their theta hierarchy, the information in interaction tensors, or a general principle of high-order reconstruction.

\section{Verification}\label{sec:verification}
The root certificate uses doubled integer coordinates. One implementation enumerates flows from standard roots; a second generates roots by reflections, checks the entire orbit of ordered $A_2$ pairs, and enumerates all $9!$ field-slot pairings. These computations certify the finite sets in Appendix~\ref{app:rootcount}. The three supplied root/selection programs and the finite-certificate campaign reproduced all ten of their deterministic JSON outputs byte-for-byte during this review. An additional larger-box enumeration and a direct 110-digit contrast evaluation corroborated the four-dimensional calculation. The outward interval computation and analytic tail, rather than the high-precision corroboration alone, provide its enclosure guarantee.

Four accepted Lean~4/mathlib modules~\cite{lean4,mathlib} verify the Euclidean resonance exclusion and actual five-cut graph-selection equivalence, conditional on supplying each edge's positive odd $\sqrt3$-sector multiplier. The written radical-independence argument constructs that premise. The lattice counts, theta identities, Wick normalization, convergence, Laplace uniqueness and finite-data certificate are supported separately and are outside the formal scope. Appendix~\ref{app:formal} states the precise interface and evidence map.

The accepted sources and saved build records were inspected; Lean was not rebuilt in this review. Their historical dependency configuration remains necessary for a clean-machine formal build. Distinct AI-written implementations and internal AI reviews provide useful checks, but do not constitute external human peer review. Historical blinded assessments cover Original plus DRE1 only, not the complete lineage through DRE8.

\clearpage\onecolumn
\section*{Research contributions and AI use}
Mark Gladden conceived and directed AbPh at EQP AI, developed its prototype orchestration and research controls, and supervised the research and manuscript preparation. OpenAI language models contributed substantively to hypotheses, derivations, code, literature comparison, criticism, scoped formalization and writing. Narrative prompts used in the research workflow supply no mathematical evidence; their effectiveness is not tested here. The author retains responsibility for final review and submission. This manuscript has undergone AI scientific review, not external human peer review.

\section*{Acknowledgments and availability}
EQP AI supported the prototype research workflow. The author acknowledges the researchers cited for the lattice constructions, theta identities and inverse-spectral methods, and the Lean and mathlib contributors. The supplementary package contains editable sources, figures and generating code, exact arithmetic certificates, accepted Lean sources and saved build evidence, and a claim map. It also retains the unchanged scientific input archive and the previously supplied comparison texts for private review. Newly identified sources are indexed by original URL and version. A public versioned research archive has not yet been deposited.

\appendix

\renewcommand{\theequation}{\thesection\arabic{equation}}
\counterwithin*{equation}{section}
\section{Analytic details of the observation map}\label{app:analytic}
Normal ordering excludes all self-contractions at an insertion. For each remaining graph, spatial integration of its Fourier factors gives one momentum-conservation constraint per vertex. Choose an orientation, a spanning tree in each component, and free momenta on the chords. Solving the tree constraints gives a unique flow for every chord assignment in $\Gamma^g$, since only integer sums and differences are used. The redundant constraint in each component is then automatic.

This parametrization justifies the convergence estimate in Lemma~\ref{lem:access} without an ultraviolet cutoff in the final answer. Each chord momentum is an actual edge momentum, so $\sum_e|p_e|\ge\sum_a|k_a|$. For positive minimum time gap, every edge separation is bounded below by that gap, and the resulting product of exponentially decaying lattice sums is finite. Finite spectral cutoffs converge to the same Wick sum by absolute convergence. This defines the required separated-time correlation even when the equal-time composite is only a form.

For completeness, the Laplace uniqueness step can be reduced to ordinary polynomial approximation. Suppose the difference of two joint-energy measures has transform zero at every positive gap vector. Tilt by $e^{-\boldsymbol\tau_0\cdot\boldsymbol\sigma}$ for one fixed $\boldsymbol\tau_0>0$, obtaining a finite signed measure $\mu$. Push it forward under $z_r=e^{-\sigma_r}$ to $[0,1]^{n-1}$. For every multi-index $\ell\in\N_0^{n-1}$, its monomial moment is the original transform at $\boldsymbol\tau_0+\ell$, and hence zero. Polynomials are dense in continuous functions on the compact cube, so the pushforward measure is zero. The exponential coordinate map is injective on finite joint energies; the original tilted and untilted measures therefore agree. This argument uses exact all-gap data and yields no stability modulus for approximate transforms.

The normalization in \eqref{eq:wick} is independent of graph connectivity. Each of the $n$ integrations contributes $V_\Gamma$, while each of the $e=3n/2$ propagators contributes $V_\Gamma^{-1}$. For a fixed multiplicity matrix, there are $(3!)^n/\prod m_{ij}!$ pairings of the labelled field factors. The multiple edges in the momentum sum are distinct propagator factors. No additional division by a graph automorphism group is appropriate because insertion times label the vertices.

\section{Finite root and graph certificates}\label{app:rootcount}
This appendix describes the finite arithmetic supporting Table~\ref{tab:graphs}. It is a computer-assisted enumeration over fully specified finite sets, accompanied by an independent construction of the same roots and multiplicities. It is not part of the Lean companion.

\subsection{Root coordinates and completion algorithm}
Let $D_n=\{z\in\Z^n:\sum_i z_i\in2\Z\}$ and $h_n=(1/2,\ldots,1/2)$. For $n=8,16$ write $D_n^+=D_n\cup(h_n+D_n)$; then $E_8=D_8^+$. The squared-norm-two vectors are exactly the coordinate sets described in Section~\ref{sec:count}. The spinor coset of $D_{16}^+$ has minimal squared norm four. These descriptions also make the root enumeration independent of any floating-point eigensolver.

\noindent\begin{minipage}{\textwidth}
Use doubled coordinates, so every root has integer coordinates and squared norm eight. Let $R$ denote the resulting finite set and choose
$a=(2,-2,0,\ldots)$, $b=(0,2,-2,0,\ldots)$, $c=-a-b$.
The fixed-first-row count is given by the following exhaustive procedure:
\par\noindent
\begin{verbatim}
total = 0
for d in R:
    if -a-d not in R:
        continue
    for e in R:
        f = -d-e
        if f in R and -b-e in R and -c-f in R:
            total += 1
\end{verbatim}
\end{minipage}
All vectors in the last row are roots exactly under the displayed membership tests. Their sum is automatically zero because each of the first two rows sums to zero. Conversely every admissible root array has one and only one second row visited by these loops, so no completion is omitted or multiply counted. The output for each $d$ is exported, including all admissible $e$ indices.

The finer completion histogram is shown below in physical, undoubled inner products. Entries in a cell are ``number of $d$ choices $\times$ admissible $e$ choices.''
\begin{center}
\begin{tabular}{cccl}
\toprule
$\inner b d$ & $\inner c d$ & $E_8\oplus E_8$ & $D_{16}$\\
\midrule
$-1$ & $2$ & $1\times1$ & $1\times1$\\
$0$ & $1$ & $27\times10$ & $26\times2+1\times26$\\
$1$ & $0$ & $27\times10$ & $26\times2+1\times26$\\
$2$ & $-1$ & $1\times1$ & $1\times1$\\
\bottomrule
\end{tabular}
\end{center}
The first implementation checks all 480 root norms and all 56-neighbor counts. The second generates the roots by simple reflections and, for $E_8\oplus E_8$, the isometry exchanging the two blocks. Its breadth-first orbit traversal on the representative ordered pair visits exactly
\[
 \{(u,v)\in R^2:\inner u v=-4\},
\]
not merely a set of the same cardinality. This explicit set equality establishes that every ordered first row has the computed number of completions. The traversal contains $26\,880$ pairs for each lattice. An additional split of the $E_8$ fixed-row completions by integer/half-integer types is $62+160+160+160=542$.

\subsection{All multiplicity matrices}
There are ten nonnegative integer rows of length three summing to three. Choose the first two rows $r,s$, requiring $r_j+s_j\le3$ in each column; the last row must be $(3-r_1-s_1,3-r_2-s_2,3-r_3-s_3)$. This enumerates all 55 matrices once. Canonicalizing under the $3!\times3!$ row/column permutations gives the five representatives in Table~\ref{tab:graphs} and orbit sizes $6,18,18,12,1$.

For a triple-edge component, choose the first root in 480 ways and its partner in 56 ways; the third is forced. For a double-edge pair, the external momentum fixes the sum of the internal momenta, leaving 56 ordered decompositions. Repeatedly removing these pairs gives \eqref{eq:bubblecounts}. The remaining simple matrix is $K_{3,3}$ and is handled by the completion count. The two implementations compare the resulting total and connected sums exactly.

Independently enumerate the $9!$ bijections of the early field slots with the late ones, recording for each pairing the induced $3\times3$ matrix. Each empirical multiplicity equals $(3!)^6/\prod m_{ij}!$. This verifies the weights, including parallel-edge factors. A separate enumeration without assuming bipartiteness finds 760 six-vertex loopless cubic multigraphs. Of these, 55 meet the crossing condition; 31 of those selected graphs are connected.

The complete weighted numerators are
\[
 T_E=26\,610\,676\,028\,375\,040,\qquad
 T_D=26\,610\,194\,448\,875\,520.
\]
For the connected classes, multiplication by the common propagator factor gives
\begin{equation}\label{eq:connectedcoeff}
 C_E^{\mathrm{conn}}=\frac{47\,416\,259\,520}{V^3 3^{9/2}},\qquad
 C_D^{\mathrm{conn}}=\frac{46\,475\,674\,560}{V^3 3^{9/2}}.
\end{equation}
Their difference is \eqref{eq:coefficientdifference}. The disconnected classes account for the large common part of the full moment coefficient.

\section{The finite four-dimensional certificate}\label{app:finite}
\subsection{The pair and the nuisance observable}
Use the reciprocal squared-momentum Gram matrices
\begin{equation}\label{eq:schiemann}
\begin{gathered}
 Q_1=\begin{pmatrix}4&2&0&1\\2&8&3&1\\0&3&10&5\\1&1&5&10\end{pmatrix},\\
 Q_2=\begin{pmatrix}4&0&1&1\\0&8&1&-4\\1&1&8&2\\1&-4&2&10\end{pmatrix}.
\end{gathered}
\end{equation}
These are Schiemann's isospectral, nonisometric forms in the convention recorded by Nilsson, Rowlett, and Rydell~\cite[Sec.~4.2]{nilsson}. They are twice the Gram matrices used by Cervi\~no and Hein~\cite[Sec.~4.3]{cervinoheat}; the common scaling is fixed here, including in the mass and sample times. Both determinants equal $1729$, so $V_4=(2\pi)^4/\sqrt{1729}$. The global isospectrality and nonisometry are imported mathematical results, not conclusions from a finite norm histogram.

Set $m=1$ and specify the nuisance observable as
\begin{equation}\label{eq:smearednuisance}
 A_{\mathrm{obs}}(t)=A(t)+c+\int_{M_\Gamma}h(x)\phi(t,x)\,dx,
 \qquad c\in\R,
\end{equation}
with a fixed real spatial smearing $h$; smooth $h$ is sufficient. The scalar, linear and normal-ordered cubic terms create mutually orthogonal zero-, one- and three-particle vacuum sectors. Their two-point functions therefore add, giving
\begin{equation}\label{eq:normalized}
\begin{split}
 y(t)&=\frac{4V_4}{3}G_2^{\mathrm{obs}}(t)\\
 &=S_\Gamma(t)+a+b_0e^{-t}+\sum_{i>0}\beta_i e^{-\omega_i t},
 \qquad a,b_0,\beta_i\ge0,
\end{split}
\end{equation}
where $S_\Gamma$ is the sum in \eqref{eq:g2} without its prefactor. A constant $h$ produces only the zero-mode term $b_0e^{-t}$; nonconstant smearing permits the nonzero-mode weights $\beta_i$. Its contribution is assumed to obey
\begin{equation}\label{eq:nuisance}
 \sum_{i>0}\beta_i e^{-3\omega_i}\le B.
\end{equation}
The metric candidates, mass, gain, and times are known exactly. There is no bound on $a$ or $b_0$; these two terms are removed algebraically. The stated observation error is an absolute error after the normalization in \eqref{eq:normalized}.

\subsection{Filter and decision rule}
Let $\Delta=\log2$ and use the three gaps $3,3+\Delta,3+2\Delta$. The filter is \eqref{eq:filter}.
On $e^{-Et}$ the filter multiplies its value at $t=3$ by
\begin{equation}\label{eq:polynomial}
 P(2^{-E})=(2^{-E}-1)(2^{-E}-\tfrac12).
\end{equation}
It annihilates $E=0,1$. For $E>1$, $0<P(2^{-E})<1/2$. The remaining nuisance therefore contributes in $[0,B/2]$. If each sample has error at most $\epsilon$, the filtered observation has error at most $3\epsilon$.

\begin{proposition}[Certified finite-family decision]\label{prop:finite}
Assume the true model is one of the listed candidates. Suppose a finite calculation encloses candidate $j$'s truncated pure contrast in $[L_j,U_j]$ and a proved tail bound is $0\le F_j-F_{j,\mathrm{trunc}}\le T_j$. Form
\begin{equation}\label{eq:intervals}
 I_j=[L_j,U_j+T_j+B/2].
\end{equation}
Retain the candidates whose intervals intersect $[\widehat F-3\epsilon,\widehat F+3\epsilon]$. If the distance between any two candidate intervals exceeds $6\epsilon$, the retained set is the correct singleton for every allowed nuisance and observation error.
\end{proposition}
\begin{proof}
The true filtered signal belongs to its own interval and lies within $3\epsilon$ of $\widehat F$. If another interval met the observation interval, its distance from the true signal would be at most $6\epsilon$, contradicting the separation assumption.
\end{proof}

\subsection{The finite computation}
For \eqref{eq:schiemann}, enumerate all momenta with squared norm at most $80$, retaining a triangle only when all three momenta are present. There are 787 retained vectors in each lattice. The finite contrasts are
\begin{equation}\label{eq:finitevalues}
\begin{aligned}
 F_{1,80}&\simeq4.0536021530829756\times10^{-5},\\
 F_{2,80}&\simeq4.0536019197945010\times10^{-5}.
\end{aligned}
\end{equation}
The computation uses outward enclosures, not these rounded values. The all-mode tail estimate below gives
\begin{equation}\label{eq:tailvalue}
 T_j<5.206200\times10^{-14}\qquad(j=1,2).
\end{equation}
For $B=\epsilon=10^{-13}$, the distance between the intervals \eqref{eq:intervals} satisfies \eqref{eq:gapvalue}.
Proposition~\ref{prop:finite} therefore certifies the candidate from the three normalized samples.

\subsection{A bound for every omitted momentum triangle}
Keep $m=1$ and the filter in Section~\ref{sec:finite}. Write $r=-p-q$ and $\omega_p=\sqrt{1+|p|^2}$. The massive triangle inequality gives $\omega_q+\omega_r\ge\omega_p$. Hence for $0\le\theta<1$,
\begin{equation}\label{eq:tailtriangle}
 \omega_p+\omega_q+\omega_r
 \ge(1+\theta)\omega_p+(1-\theta)(\omega_q+\omega_r).
\end{equation}
Let $Z(s)=\sum_{p\in\Gamma}e^{-s\omega_p}$ and
$T_L(s)=\sum_{|p|^2>L}e^{-s\omega_p}$. Every omitted triangle has at least one omitted edge. A union bound over its three edges, the denominator bound $\omega_p\omega_q\omega_r\ge1$, and $P\le1/2$ yield
\begin{equation}\label{eq:fulltail}
 0\le F-F_L\le\frac32 e^{-(1-\theta)t}
 T_L((1+\theta)t)Z((1-\theta)t).
\end{equation}
For example, if $p$ is omitted, use \eqref{eq:tailtriangle}, bound the $r$ factor by $e^{-(1-\theta)t}$, and sum freely over $q$ to obtain one third of the right side. Symmetry supplies the other two terms. Overcounting only enlarges this upper bound.

For $0<\eta<1$ and $\Omega=\sqrt{1+L}$,
\begin{equation}\label{eq:normtail}
 T_L(s)\le e^{-\eta s\Omega}Z((1-\eta)s).
\end{equation}
If integer coordinates satisfy $\omega_n\ge\kappa\norm n_1$, then a product of geometric series gives
\begin{equation}\label{eq:latticebound}
 Z(s)\le\left(\frac{1+e^{-\kappa s}}{1-e^{-\kappa s}}\right)^4.
\end{equation}
For the matrices \eqref{eq:schiemann}, the leading principal minors of $Q_j-2I$ are respectively
\[
 (2,8,46,145),\qquad (2,12,64,253).
\]
They are positive, so $n^{\mathsf T}Q_jn\ge2\norm n_2^2\ge\frac12\norm n_1^2$. In particular $\kappa=2/3$ is valid. Substituting
\[
 t=3,\quad L=80,\quad\theta=17/20,\quad\eta=9/10,\quad\kappa=2/3
\]
into \eqref{eq:fulltail}--\eqref{eq:latticebound}, with outward rounding, gives
\begin{equation}\label{eq:precisetail}
 T_j<5.206199038619684\times10^{-14}.
\end{equation}
The shorter upper bound \eqref{eq:tailvalue} is rounded outward. Without the filter factor $1/2$, twice this quantity bounds the raw normalized signal remainder; positivity makes the first-time bound valid at later sample times as well.

\subsection{Completeness and interval arithmetic}
For positive-definite $Q$, Cauchy--Schwarz in the $Q$ inner product gives
$n_i^2\le(n^{\mathsf T}Qn)(Q^{-1})_{ii}$. Thus every vector within the cutoff lies in
\[
 |n_i|\le\left\lfloor\sqrt{80(Q^{-1})_{ii}}\right\rfloor.
\]
Exact rational inversion gives the bounds $(4,3,3,3)$ for both candidates. Filtering this complete integer box by $n^{\mathsf T}Qn\le80$ yields 787 points in each case. Enumerating every ordered pair and testing $r=-p-q$ for membership gives $235\,003$ and $234\,931$ ordered triangles. Sorting their three squared-frequency entries preserves the symmetric propagator product while retaining the ordered multiplicity.

The code encloses square roots, exponentials, and logarithms with 65-digit Decimal arithmetic: it takes the adjacent representable numbers around correctly rounded endpoint values. Ordinary interval arithmetic uses directed rounding, and negation uses exact sign copying. Single-edge weights are rounded outward to rational intervals with denominator $10^{40}$; the products of three weights and their multiplicity sums then use exact integers with denominator $10^{120}$. The signed filter is evaluated with outward interval operations. This supports the finite intervals without relying on binary floating-point agreement. The interval helper and Python's documented rounding behavior~\cite{decimal} remain part of the computational trust base.

The exact candidate intervals are retained as rational numbers in the accompanying data. Convenient outward display enclosures are
\begin{equation}\label{eq:displayintervals}
\begin{aligned}
 I_1&\subseteq[0.00004053602153082975,\ 0.00004053602163289175],\\
 I_2&\subseteq[0.00004053601919794501,\ 0.00004053601930000701].
\end{aligned}
\end{equation}
The reported gap \eqref{eq:gapvalue} is calculated from the exact intervals, including both the all-mode tail allowance and $B/2=5\times10^{-14}$ in the upper endpoint of each interval. It does not use the rounded display enclosures. The finite-sum contrast difference is about $2.332884746\times10^{-12}$, while the complete candidate gap is about $2.230822756\times10^{-12}$.

For example, the displayed enclosures already have a gap exceeding $2.23082274\times10^{-12}$, comfortably above $6\epsilon$. The exact interval-separation argument, rather than the number of simulated trials, proves the uniform decision guarantee. Multiple retained candidates mean abstention; an empty retained set signals inconsistency with the stated model and error bounds. The data do not establish how many physical repetitions would be needed to estimate the three correlation values with the stipulated absolute error. No claim of three detection shots is intended.

\section{Formal statement and evidence map}\label{app:formal}
Four supplied modules use Lean~4~\cite{lean4} and mathlib~\cite{mathlib}. Their main theorem is
\begin{center}\small
\texttt{C148MassOne.OrderedCubicGraph.}\\
\texttt{physical\_five\_cut\_selection\_iff}.
\end{center}
Each edge carries an actual finite-dimensional real vector $p_e$ and an explicit positive odd integer $k_e$ satisfying
\begin{equation}\label{eq:leanscope}
 (k_e\sqrt3)^2=1+\norm{p_e}^2.
\end{equation}
For an ordered loopless six-vertex cubic multigraph with momentum conservation, the theorem proves that the five actual cut-frequency sums equal \eqref{eq:target} if and only if all edges cross the early--late partition and have squared momentum norm two. The proof derives the nine-edge count, excludes the norm-26 and norm-74 local alternatives using Euclidean inequalities, and proves both directions of the cut statement.

The squarefree-radical argument producing the premise \eqref{eq:leanscope} from arbitrary modes of an even lattice is written in Lemma~\ref{lem:selector}, but is not formalized in these modules. The concrete lattices, root-flow counts and orbit uniformity, Wick factors and normalization, theta identities, positive-time convergence, Laplace uniqueness, and full threshold theorem also lie outside the formalized scope. So does the finite-sample certificate. An argument outside Lean is not thereby missing; these steps have the analytic or computational support specified above.

The supplied cold-build records show four successful modules and an axiom audit containing only standard Lean foundations. Their accepted sources and saved evidence were inspected for this draft; Lean was not rerun here. The packet does not establish a clean-machine standalone build: the exact historical dependency configuration still needs to be recovered for such a release. It is a partial formal companion, not kernel verification of every claim in the article.

The four accepted files are listed below.
\begin{center}\small
\begin{tabular}{ll}
\texttt{C148MassOneGeometry.lean} & \texttt{C148EarlyVertex.lean}\\
\texttt{C148SixVertexSelection.lean} & \texttt{C148PhysicalCutSelection.lean}
\end{tabular}
\end{center} Their graph interface has a finite type of distinct edge labels and endpoints in \texttt{Fin 6}, ordered strictly from tail to head. Parallel edges are allowed, self-loops are excluded, and connectivity is not assumed. Every vertex has total degree three. The formal momentum space is \texttt{Fin n} $\to\R$ for arbitrary finite $n$.

Each \texttt{SectorMode} contains the actual momentum, a positive odd natural multiplier, and the mass-shell equation \eqref{eq:leanscope}. The physical frequency is the positive square root $\sqrt{1+\norm p^2}$; the modules prove that this equals $k\sqrt3$. With zero-based vertices, the selected partition is $\mathrm{tail}(e)<3\le\mathrm{head}(e)$. The main theorem's five-cut formulation therefore matches the one-based statement of Lemma~\ref{lem:selector} after the external frequency-sector construction.

\begin{center}
\small
\begin{tabularx}{\textwidth}{@{}p{0.27\textwidth}X p{0.22\textwidth}@{}}
\toprule
Scientific step & Support retained in the package & Accepted Lean status\\
\midrule
Squarefree frequency reduction & Written proof in the retained source and Section~\ref{sec:selector} & External premise construction\\
Euclidean resonance exclusion & Actual norm identities and momentum conservation & Verified conditionally\\
Ordered six-vertex selection & Degree, endpoint cut updates, induction, and converse & Verified conditionally\\
Concrete root counts and orbit & Explicit coordinates, reflection orbit, integer enumeration & Outside scope\\
All 55 graphs and Wick factors & Complete matrix and field-slot enumerations & Outside scope\\
Low-order theta equality & Classical literature and graph reduction & Outside scope\\
Convergence and coefficient access & Analytic arguments in Section~\ref{sec:access} and Appendix~\ref{app:analytic} & Outside scope\\
Three-sample certificate & Analytic tails and outward computation & Outside scope\\
Finite noisy Milnor $G_6$ acquisition & Not supplied by the retained work & Unresolved scientific task\\
\bottomrule
\end{tabularx}
\end{center}

The supplied successful run uses Lean $4.35.0$-rc4. The four source files and saved logs match the hashes in the supplied axiom audit; its 19 theorem audits list only the standard foundational axioms. This is inspection of saved evidence, not a new compilation.

\end{document}